\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype}
\usepackage[dvipsnames]{xcolor}
\usepackage{booktabs}
\usepackage{tikz}

\usepackage[colorlinks=true,allcolors=blue]{hyperref}

\usepackage{enumitem}
\setlist{topsep=4pt,itemsep=2pt}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\F}{\mathbb F}
\newcommand{\twr}{\operatorname{tower}}
\newcommand{\cG}{\mathcal G}
\newcommand{\SV}{\operatorname{SV}}
\newcommand{\cL}{\mathcal L}
\newcommand{\ba}{\mathbf a}
\newcommand{\bb}{\mathbf b}

\title{Deterministic Polynomial Identity Testing for\\Bounded-Read Arithmetic Formulas}

\author{{Shiva Kintali}\footnote{Email: \texttt{shiva.kintali@gmail.com}\ \ \ \ \ Homepage: \href{https://shivakintali.github.io/}{\nolinkurl{shivakintali.github.io}}  }}

\date{December 2, 2026}

\begin{document}
\maketitle

\begin{abstract}
We give deterministic identity tests for arbitrary-depth commutative
arithmetic formulas in which each variable labels at most $k$ leaves.
The tests allow nonmultilinear subformulas and fields of any
characteristic. For fixed $k$, the white-box test uses polynomially many
base-field operations and zero tests in the formula size and runs in
polynomial bit time over $\F_2$. The black-box test costs
$2^{O_k(\log^2(n+2))}$ for $n$ variables, counting scalar queries and
work outside the oracle. It assumes access to an evaluation field
with sufficiently many scalars. Its cost is also bounded by
$f(k)2^{(\log_2(n+2))^3}$ for a computable function $f$.

Both proofs find a monomial on $O_k(1)$ variables after a shift.
For the white-box test, every proper subformula is nonzero at the
shift. For the black-box test, it suffices that the subformulas off
one root-to-leaf path are nonzero there. This permits a fresh block of
Shpilka--Volkovich parameters at each doubling of the bound on the
number of variable leaves.
\end{abstract}

\noindent {\bf Use of AI}: The author discovered various parts of the proofs using Codex.

\section{Introduction}

Polynomial identity testing (PIT) asks whether an arithmetic
computation represents the formal zero polynomial. A formula over
a field $K$ is a rooted tree with scalar or variable leaves and binary sum
or product gates. It computes a polynomial in $K[x_1,\ldots,x_n]$
at the root. Its size $s$ counts nodes. A \emph{read-$k$} formula
has at most $k$ leaves per variable. The depth is arbitrary, and
the two inputs to a multiplication gate may use the same variable.

The \emph{white-box} test receives the tree. The \emph{black-box}
test receives $n,k$ and an oracle that evaluates the polynomial over
a specified extension field $E\supseteq K$, which may be $K$ itself.
A \emph{hitting set} for a class of polynomials is a finite set
of points at which every nonzero polynomial in the class has
at least one nonzero evaluation.

\begin{theorem}[White-box identity testing]\label{th:white}
For every fixed integer $k\ge1$, a deterministic algorithm decides
whether a read-$k$ formula of size $s$ over any field $K$ computes
the zero polynomial. For a constant $c_k$ depending only on $k$,
it uses at most $(s+1)^{c_k}$ additions, multiplications and zero tests
in $K$, and at most $(s+1)^{c_k}$ further steps on integers and pointers
of $O_k(\log(s+1))$ bits. Over $\F_2$ it runs in polynomial bit time.
\end{theorem}

\begin{theorem}[Black-box identity testing]\label{th:black}
For positive integers $n,k$, one deterministic algorithm generates
a hitting set for $n$-variable read-$k$ formulas over any field in
the evaluation model of Section~\ref{sec:black}. Set $D=kn$ and
$r=1+h_k\lceil\log_2 D\rceil$, where $h_k$ is the integer
defined in~\eqref{eq:support-bound}. The query bound is
\begin{equation}\label{eq:queries}
 Q=\bigl[(D+1)(D(n-1)+1)\bigr]^r
\end{equation}
The algorithm generates at most $Q$ query points, with possible
repetitions. For fixed $k$ the total cost is
$2^{O_k(\log^2(n+2))}$, counting queries and work outside the oracle.
\end{theorem}

\begin{corollary}[Absolute quasipolynomial exponent]\label{cor:absolute}
There is a computable function $f$ such that the algorithm of
Theorem~\ref{th:black}, given $n,k\ge1$, has cost at most
\[
 f(k)\,2^{(\log_2(n+2))^3}.
\]
\end{corollary}

\paragraph{Small sets of coordinates suffice.}
A point $\sigma$ over an extension of $K$ is an \emph{anchor}
if every proper subformula has a nonzero value at $\sigma$
(Definition~\ref{def:anchor}). The \emph{support} of a monomial is the
set of variables with positive exponent. Given a read-$k$ formula for a nonzero
$f$ and an anchor $\sigma$, Lemma~\ref{lem:witness} gives a
nonzero coefficient in $f(\sigma+z)$ on a support of size bounded
solely in terms of $k$. Setting the other increments to zero
preserves that coefficient. Over a sufficiently large field,
we can therefore find a nonzero evaluation by varying only those
coordinates.

For example, over $\mathbb Q$ the read-two formula
$\bigl[x y+(2-x)(2-y)\bigr]-2$ has an anchor at $(1,1)$.
Implement the two inner subtractions by multiplication by $-1$
and addition of $2$, and add the scalar $-2$ at the root.
At $(1,1)$ the two products give $1$ and their sum gives $2$.
The other proper subformulas have values among $1,-1,2,-2$.
Expanding gives $2(x-1)(y-1)$, so the shifted polynomial is
$2z_xz_y$. Changing either coordinate alone gives zero.

Lemma~\ref{lem:weak} gives a variant for the black-box proof.
It permits arbitrary values along one root-to-leaf path and requires
nonzero values at the roots of all subtrees off that path. To prove
the two lemmas, we restrict to the support of a monomial that is
minimal under inclusion. Every surviving monomial uses all of
those variables. If too many variables remain, we can choose
some of them and use their order along paths to express the
restriction as a linear functional of a matrix product.
The path union includes the prescribed path when there is one.
Every side subtree then satisfies the relevant nonzero-value
hypothesis. This makes the constant matrices invertible.
A dimension argument gives a nonzero monomial omitting one of the
chosen variables, a contradiction.

\paragraph{How the tests use these bounds.}
The white-box algorithm visits nodes from the leaves up. It
maintains a point where every previously certified nonzero subformula
has a nonzero value. Using the earlier zero decisions to simplify
the current subformula makes this point an anchor for it. The
algorithm looks for a nonzero value by varying a bounded number
of coordinates. On the line parametrized by the old and new
points, each previously certified nonzero polynomial has a
nonzero value at the old point, and the current polynomial is
nonzero at the new point. Each univariate restriction is therefore
nonzero. A sufficiently large grid contains a parameter at which
all these restrictions have nonzero values.

For the black-box proof, take a formula for a nonzero $f$ and remove
identically zero subformulas. Follow a path that always takes a
child with the most variable leaves. Every off-path subtree then
has at most half as many variable leaves as
the whole tree. At a symbolic point supplied by the generator for
smaller formulas, all these subformulas are nonzero polynomials in
the same parameters. Treating the parameters as indeterminates in a
rational function field gives the common point needed by
Lemma~\ref{lem:weak}. Fresh parameters can vary the witness
coordinates and hold the others fixed. This doubles the bound
on the number of variable leaves covered by the generator.
A finite parameter grid turns the generator into scalar queries.

\paragraph{Related work.}
Random evaluation avoids expanding a formula with exponentially many
monomials. A nonzero polynomial of total degree $d$ vanishes on at most
a $d/|A|$ fraction of $A^n$ for any nonempty finite set $A$ in the
evaluation field~\cite{DL,Schwartz,Zippel}. Derandomizing PIT is a central
problem in algebraic complexity~\cite{SY}. For general arithmetic
circuits over the integers, a deterministic polynomial-time test would
imply that $\mathrm{NEXP}\nsubseteq\mathrm{P}/\mathrm{poly}$ or that the
permanent requires superpolynomial-size arithmetic circuits~\cite{KI}.

Anderson, van Melkebeek and Volkovich gave polynomial-time white-box
and quasipolynomial-time black-box tests for fixed read bound $k$ under
multilinearity at every node~\cite[Theorem~1.1]{AMV}. Their extension to
sparse polynomials at the leaves requires disjoint variable sets at
the two inputs of each multiplication gate~\cite[Theorem~1.2]{AMV}.
For general read-four formulas, Kaplan and Shpilka obtained
polynomial-time white-box and quasipolynomial-time black-box tests
in characteristic zero or at least five~\cite[Theorems~2 and~3]{KS}.
Their read-four bound uses $9\log_2 n+O(1)$ parameter pairs when
instantiated with the Shpilka--Volkovich generator. They also give
hitting sets for these polynomials under invertible affine changes of
variables~\cite[Theorem~10]{KS}.
Theorems~\ref{th:white} and~\ref{th:black} extend polynomial-time
white-box and quasipolynomial-time black-box testing to general
read-$k$ formulas for every fixed $k$, including
read four in characteristics two and three and fixed $k\ge5$ in
every characteristic.

Prakriya reduced testing read-$(k+1)$ formulas to testing
sums of four read-$k$ formulas. The same work gives
quasipolynomial black-box tests for read two and three and a
polynomial white-box test for read three~\cite[Theorems~3.1, 3.2,
3.14 and~3.15]{Pra}. Shamir independently obtained a quasipolynomial
hitting set for read two~\cite{Shamir,KS}. Mahajan, Raghavendra Rao
and Sreenivasaiah gave polynomial-time white-box tests for read
two and three over the integers with constants in
$\{-1,0,1\}$~\cite[Theorems~4 and~5]{MRS}. Bisht, Gupta, Nimbhorkar
and Volkovich obtained an $O(\log s+\log q)$-space test for
multilinear read two over finite fields of size $q>n$. They also
state a logspace extension to general read-two formulas
without proof~\cite[Theorem~4.7 and Remark~4.8]{BGNV}.

Polynomial-time tests are known for read-once formulas and bounded
sums of them~\cite{SV,MV}. For sums of two products of read-once
formulas, Mahajan, Raghavendra Rao and Sreenivasaiah gave a
polynomial-time white-box test over $\mathbb Q$~\cite[Theorem~1]{MRSabove}.
Bisht, Gupta and Volkovich gave a black-box test polynomial in $n$
and the degree bound over a sufficiently large evaluation
field~\cite[Theorem~1]{BGV}. Agrawal, Saha, Saptharishi and
Saxena gave polynomial-time black-box tests for constant-depth,
constant-occurrence formulas in characteristic zero or
characteristic above a size-dependent bound~\cite[Theorem~1.2]{ASSS}.
Read-$k$ formulas admit polynomial-overhead simulations by read-$k$
oblivious algebraic branching programs~\cite[Section~1.3 of the preprint]{AFSSV}.
In this model, the output is an entry of a
product of matrices, each depending on a single variable, and
each variable can occur in at most $k$ factors. For fixed $k$
and polynomial width and degree,
Anderson, Forbes, Saptharishi, Shpilka and Volk gave a subexponential
test with access to the variable order of the branching
program~\cite[Theorem~1.7 of the preprint]{AFSSV}.

Our support bounds use a hardness-of-representation argument.
After a suitable shift, divisibility by a product of many
distinct variables is incompatible with a nonzero polynomial
having a formula of the given kind~\cite{SV,AMV,BGV,Pra,KS}.
Anderson, van Melkebeek and Volkovich use shifts at which selected
nonzero derivatives remain nonzero~\cite[Lemma~1.3]{AMV}.
Prakriya uses the coefficients of $x_i^k$ to bound divisibility by
$\prod_i x_i^k$ for sums of read-$k$ formulas~\cite[Theorem~3.3]{Pra}.
Our support lemmas use values of the subformulas themselves.
The path-selection argument arranges the retained variables in a
common order along the formula tree, adapting order-extraction
ideas for read-$k$ sequences~\cite[Section~5.2 of the preprint]{AFSSV}.
The resulting matrix product has invertible constant factors, so
the concentration bound of Agrawal, Gurjar, Korwar and Saxena
applies~\cite[Lemma~26 in the author version]{AGKS}. See
also~\cite{ASS,FSS} for the use of shifts in low-support concentration.
The black-box proof adds a second generator to a shift generator,
as in the argument following Lemma~1.3 of~\cite{AMV}. Here the one-path
lemma lets us obtain the shift by induction on the number of variable
leaves.

Section~\ref{sec:structure} develops the shared tree and matrix lemmas,
and Section~\ref{sec:support} proves the support bounds.
Sections~\ref{sec:algorithm} and~\ref{sec:black} give the two tests.
Section~\ref{sec:remarks} discusses the constants and open bounds.

\section{Path selection and matrix concentration}\label{sec:structure}

\subsection{Selecting variables read in a common order}

The labels in this subsection will be variables of a formula.
We seek a subset of labels whose occurrences lie in side subtrees
of a few paths. The order of the subtrees along those paths will
let us collect all contributions of a variable into one matrix
factor.

Let $\mathcal T$ be a finite rooted tree in which every vertex has at
most two children. Let $U$ be a nonempty union of root-to-leaf paths
in $\mathcal T$. A vertex of $U$ with two children in $U$ is a
\emph{branching vertex}. A vertex with exactly one child in $U$ is a
\emph{position}. A \emph{chain} is a maximal consecutive sequence of
positions along a path in $U$. We order a chain from the root toward
the leaves and write $u<u'$ when $u$ lies above $u'$ on the chain.

If a position $v$ has a child outside $U$, the subtree rooted at
that child is the \emph{side subtree} hanging at $v$. There is at
most one such subtree per position. Since $U$ contains the
ancestors of each of its vertices, the path from the root to a
vertex outside $U$ leaves $U$ only once. The last vertex $v$ on this
path in $U$ has one child in $U$ and another outside it, so $v$
is a position. The outside vertex belongs to the side subtree
hanging at $v$ and \emph{attaches} to $U$ at $v$.

Some leaves of $\mathcal T$ carry labels, at most one per leaf. Once
a set of labels is selected, the leaves carrying them are the
\emph{selected leaves}. A position is \emph{occupied} if a side subtree
hangs there and contains a selected leaf. Figure~\ref{fig:two-runs}
shows an example.

\begin{figure}[!htbp]
\centering
\begin{tikzpicture}[
  union edge/.style={draw=MidnightBlue, line width=1pt},
  side edge/.style={draw=black!65, line width=0.45pt},
  leaf/.style={draw=black!65, rounded corners=2pt, inner sep=2.5pt,
    minimum width=7mm, minimum height=5mm, fill=white}
]
  \coordinate (root) at (0,0);
  \node[above=2pt, font=\small] at (root) {root};
  \foreach \row/\leftlabel/\rightlabel in {1/1/3,2/2/2,3/3/1} {
    \coordinate (L\row) at (-1.55,{-0.63*\row});
    \coordinate (R\row) at (1.55,{-0.63*\row});
    \node[leaf] (LX\row) at (-2.85,{-0.63*\row}) {$x_{\leftlabel}$};
    \node[leaf] (RX\row) at (2.85,{-0.63*\row}) {$x_{\rightlabel}$};
    \draw[side edge] (L\row) -- (LX\row);
    \draw[side edge] (R\row) -- (RX\row);
  }
  \node[leaf] (LC) at (-1.55,-2.62) {$c_L$};
  \node[leaf] (RC) at (1.55,-2.62) {$c_R$};
  \draw[union edge] (root) -- (L1) -- (L2) -- (L3) -- (LC);
  \draw[union edge] (root) -- (R1) -- (R2) -- (R3) -- (RC);
  \foreach \vertex in {root,L1,L2,L3,R1,R2,R3} {
    \fill[MidnightBlue] (\vertex) circle[radius=1.8pt];
  }
\end{tikzpicture}
\caption{The thick edges form the union $U$ of two root-to-leaf paths.
The root is a branching vertex of $U$. Below it, each path contains a
chain with three positions. Each side subtree is a single leaf. If
$x_1,x_2,x_3$ are selected, every position is occupied. Reading downward,
the left chain is one run whose groups follow the order $x_1,x_2,x_3$,
and the right chain is one run in the reverse order (runs are defined in
Lemma~\ref{lem:extract}). The path endpoints $c_L,c_R$ are unselected
leaves.}
\label{fig:two-runs}
\end{figure}

\begin{samepage}
\begin{lemma}[Path selection]\label{lem:extract}
Let $t\ge1$ and $m\ge3$ be integers. There is a computable positive integer
$N(t,m)$ with the following property. Let $\mathcal T$ be a rooted tree
as above in which $N\ge N(t,m)$ distinct labels each mark exactly $t$
leaves. Then one can choose $t$ root-to-leaf paths $P_1,\ldots,P_t$
with union $U$ and $m$ labels with a linear order, called the
\emph{common order}, with the following properties.
\begin{enumerate}[label=(\roman*)]
\item Every selected leaf lies outside $U$ and attaches to $U$ at a
position. Every side subtree of $U$ contains selected leaves of at most
one label. An occupied position belongs to the unique selected label
in its side subtree.
\item The occupied positions are partitioned into at most $t$
\emph{runs}. To read a run, go down one chain and skip the unoccupied
positions. A run is a consecutive part of the resulting list.
Within each run, every selected label occurs in exactly one nonempty
consecutive group of positions. From top to bottom, the groups
appear in the common order or its reverse.
\end{enumerate}
\end{lemma}
\end{samepage}

\begin{samepage}
For example, a chain with the following list of occupied labels
$1,1,2,2,3,3\,\mid\,3,2,1$ can be read as two runs, with the
bar between them. The first run has three groups of two positions.
The second has three groups of one position in reverse order.

\end{samepage}

\begin{proof}
Let $\cL$ be the set of $N$ labels with exactly $t$ occurrences
under consideration. For each such label, number its leaves from
$1$ to $t$. Call this number the \emph{type} of the leaf.
We first select paths so that different leaves of any one type
attach at different positions. We then discard labels until
different labels attach at disjoint sets of positions and admit
a common order. Step~7 bounds the initial number of labels.

\emph{Step 1. One path for each type.}
Choose $P_1,\ldots,P_t$ in turn. At step $p$, let $Q=|\cL|$ and let
$U_p$ be the union of the paths from the root to the $Q$ available
type-$p$ leaves. Suppress the vertices of $U_p$ with one child by
reconnecting each parent to the child or making the child the
root. The resulting tree has $Q$
leaves, and every internal vertex has two children. A binary tree
of height $h$ has at most $2^h$ leaves, so the resulting tree has a
root-to-leaf path with at least $\lceil\log_2Q\rceil$ internal vertices.
Let $P_p$ be the path in $\mathcal T$ to the same leaf.

Each internal vertex on the shortened path is a branching vertex
of $U_p$ on $P_p$. There $P_p$ takes one branch, and the other
contains an available type-$p$ leaf. Keep one label
from each of these side subtrees. This keeps distinct labels because
the side subtrees are disjoint and each label has just one leaf of
type $p$. Discard all other labels, including the one at the
endpoint of $P_p$. At least $\lceil\log_2Q\rceil$ labels remain, with
their type-$p$ leaves in different side subtrees of $P_p$. Further
deletions preserve this property.

\emph{Step 2. Attachments to the union.}
Let $U=P_1\cup\cdots\cup P_t$. The only leaves of $\mathcal T$ in $U$
are the endpoints of the paths. Each endpoint's label was discarded
when its path was chosen in Step~1.
Thus every available leaf lies outside $U$ and attaches at a position
of $U$. Fix a type $p$. An available type-$p$ leaf in a side subtree
$X$ of $P_p$ hanging at $v$ attaches to $U$ either at $v$ or inside $X$.
Indeed, the attachment to $U$ is the last vertex of $U$ on the path
to the leaf. That path shares $P_p$ through $v$ and enters $X$
immediately afterwards. For distinct available labels, the regions
consisting of the attachment vertex on $P_p$ and its side subtree
are disjoint. Thus the available leaves of any fixed type attach to
distinct positions of $U$.

\emph{Step 3. Disjoint attachments.}
Join two labels in a graph if some of their leaves attach at the
same position. Step~2 bounds the number of available leaves at a
position by $t$, one per type. A given label uses at most $t$
positions and conflicts with at most $t-1$ other labels at each
one. The graph therefore has maximum degree at most
$\beta=t(t-1)$. Pick a label, keep it, and remove it and all its
neighbours from the pool. Repeat until the pool is empty.
Each pick removes at most $\beta+1$ labels, so we keep at least a
$1/(\beta+1)$ fraction. The kept labels share no attachment
positions, which gives~(i).

\emph{Step 4. Uniform records.}
The tree $U$ has at most $t$ leaves. If it has $a$ leaves, $b$ positions
and $c$ branching vertices, counting edges gives $a+b+c-1=b+2c$,
so $c=a-1$. A chain can start only at the root
or at a child of a branching vertex, so there are at most
$1+2(t-1)=2t-1$ chains.

Write $\pi_p(i)$ for the attachment of the type-$p$ leaf of label
$i$. The record of a label $i$ has two parts.
\begin{itemize}
\item The chain containing $\pi_p(i)$ for each $p$.
\item The relation $<$, $=$ or $>$ between $\pi_p(i)$ and $\pi_q(i)$
whenever $p<q$ and the two positions are on the same chain.
\end{itemize}
There are at most
\[
 \rho=(2t-1)^t\,3^{t(t-1)/2}
\]
records. Keep a largest set of labels with a common record. For each
type $p$, all positions $\pi_p(i)$ of the remaining labels now lie
on a common chain $C_p$.

\emph{Step 5. Labels with the same pairwise comparisons.}
The previous step compares leaves \emph{within} a label. We now
compare leaves of \emph{different} labels. Number the remaining
labels in an arbitrary order. For $i<j$, give the pair $\{i,j\}$
a colour recording the truth of $\pi_p(i)<\pi_q(j)$ for every
ordered pair $(p,q)$ with $C_p=C_q$, including $p=q$. Attachments
of different labels are distinct, so each recorded bit determines
which position is higher. There are at most $\gamma=2^{t^2}$
colours. Step~7 proves that, with enough labels, we can retain $m$
whose pairs all have the same colour~\cite{Ramsey}. Renumber them
$1,\ldots,m$ in the inherited order. This is the common order.

\emph{Step 6. Reading off the runs.}
On a given chain, the common colour fixes the truth of
$\pi_p(i)<\pi_p(j)$ for $i<j$. Thus each type $p$ on the chain is
strictly increasing or strictly decreasing in the label. For two
distinct types $p,q$ on the chain, the common colour also fixes
the following two comparisons for all $i<j$.
\begin{center}
\begin{tabular}{ccl}
\toprule
$\pi_p(i)<\pi_q(j)$ & $\pi_q(i)<\pi_p(j)$ & Relation between $p$ and $q$\\
\midrule
true & true & interleaved, increasing\\
false & false & interleaved, decreasing\\
true & false & separated, $p$ above $q$\\
false & true & separated, $q$ above $p$\\
\bottomrule
\end{tabular}
\end{center}

\emph{Separated types.} Suppose the first comparison is true and the
second false. For $i<j$, the first gives $\pi_p(i)<\pi_q(j)$ and
the second gives $\pi_p(j)<\pi_q(i)$, since different labels cannot
attach at the same position. Thus $\pi_p(i)<\pi_q(j)$ for all distinct
$i,j$. The comparison within a label follows from Step~4. If the
common record had $\pi_q(i)\le\pi_p(i)$ for every $i$, then for
distinct $i,j$ we would have
\[
 \pi_q(i)\le\pi_p(i)<\pi_q(j)\le\pi_p(j)<\pi_q(i),
\]
a contradiction. Hence $\pi_p(i)<\pi_q(j)$ for all $i,j$, including
$i=j$. We say that $p$ and $q$ are \emph{separated}, with every position
of $p$ above every position of $q$. The opposite comparison pattern
gives $q$ above $p$ by exchanging the two types.

\emph{Interleaved types.} If both comparisons hold, choose three labels
$i<j<\ell$, possible since $m\ge3$. Then
\[
 \pi_p(i)<\pi_q(j)<\pi_p(\ell),\qquad
 \pi_q(i)<\pi_p(j)<\pi_q(\ell).
\]
Each type has a fixed direction, and these inequalities force both
directions to be increasing. The two same-type comparisons and
the two cross-type comparisons together place both positions of
label $i$ above both positions of label $j$ whenever $i<j$.
If both cross-type comparisons fail, reversing the order of the
labels interchanges the two comparisons and negates them. The
argument then gives the decreasing version. In either case the
types are \emph{interleaved}. Among these two types, the two
positions for one label lie together before or after the two
positions for any other label. The two positions of a single
label may coincide.

\emph{Runs from classes of types.} On each chain, put equal or interleaved
types in the same class. To verify transitivity, suppose $p,q$ are
interleaved and $q,r$ are interleaved. Both pairs have the direction
of $q$. Reverse the label order for this argument if necessary so
that the direction is increasing. For three labels $i<j<\ell$ in
this order, interleaving gives
\[
 \pi_p(i)<\pi_q(j)<\pi_r(\ell),\qquad
 \pi_r(i)<\pi_q(j)<\pi_p(\ell).
\]
Each inequality between labels $i$ and $\ell$ therefore holds for
every pair in that order by homogeneity. Thus $p,r$
are interleaved if distinct. This proves that equality or
interleaving is an equivalence relation on the types of the chain.
All types in a class have the same direction.

A type outside a class is separated from each type inside it.
If it were entirely below one type in the class and entirely
above another, those two types would themselves be separated,
contrary to interleaving. Thus every position of the outside type
lies before all positions of the class or after all of them.
Also, types at the same position must belong to the same class,
since separation is strict.

Thus each class occupies an interval in the list of occupied
positions on its chain. Within a class, the same-type and cross-type
comparisons order the positions by label. Depending on the
direction, all positions of label $i$ lie above all positions of
label $j$ for $i<j$, or all lie below them. This gives one
consecutive group per label, in the required order. Every type
belongs to exactly one class on exactly one chain, so there are
at most $t$ classes and hence at most $t$ runs. This proves~(ii).

\emph{Step 7. How many labels suffice.}
Put
\begin{equation}\label{eq:path-threshold}
 \mu=\gamma(m-1)+1,\qquad \nu=(\gamma+1)^\mu,\qquad
 N_0=(\beta+1)\rho\nu .
\end{equation}
In Step~1 each path choice leaves at least $\lceil\log_2 Q\rceil$
of the current $Q$ labels. To guarantee $N_0$ labels after $t$
choices, start with $N_0$ and apply $x\mapsto 2^x$ a total of $t$
times to determine the initial threshold. In symbols, define
$\twr_0(x)=x$, $\twr_{j+1}(x)=2^{\twr_j(x)}$, and take
$N(t,m)=\twr_t(N_0)$. Inductively, if at least
$\twr_{t-p+1}(N_0)$ labels are available before choosing $P_p$,
the base-two logarithm bound leaves at least $\twr_{t-p}(N_0)$.
The subsequent bounds are as follows.

\begin{center}
\begin{tabular}{@{}lr@{}}
\toprule
After & Labels remaining (at least) \\
\midrule
Steps 1--2 (choosing $P_1,\ldots,P_t$) & $N_0=(\beta+1)\rho\nu$ \\
Step 3 (independent set) & $\rho\nu$ \\
Step 4 (common record) & $\nu$ \\
Step 5 (common colour) & $m$ \\
\bottomrule
\end{tabular}
\end{center}

It remains to show that among $\nu$ labels numbered $1,2,\ldots$, with
pairs coloured by at most $\gamma$ colours, there are $m$ labels whose
pairs all have the same colour. Let $W_0$ be the set of all labels. For
$a=1,\ldots,\mu$, let $x_a$ be the least label in $W_{a-1}$, partition
$W_{a-1}\setminus\{x_a\}$ according to the colour of the pair
$\{x_a,y\}$, let $W_a$ be a largest part, and let $c_a$ be its colour. If
$|W_{a-1}|\ge(\gamma+1)^{\mu-a+1}$, then
\[
 |W_a|\ge\frac{(\gamma+1)^{\mu-a+1}-1}{\gamma}\ge(\gamma+1)^{\mu-a},
\]
where the last inequality is equivalent to $(\gamma+1)^{\mu-a}\ge1$. By
induction the construction runs for all $\mu$ steps, since each
$W_{a-1}$ has at least $\gamma+1\ge2$ elements. For $a<b$ we have
$x_b\in W_{b-1}\subseteq W_a$, so the pair $\{x_a,x_b\}$ has colour
$c_a$. Among the $\mu=\gamma(m-1)+1$ colours $c_1,\ldots,c_\mu$ some
colour occurs at least $m$ times. The corresponding labels $x_a$ are the
required $m$ labels.
\end{proof}

\begin{lemma}[Including a prescribed path]\label{lem:insert}
Let $m\ge1$ be an integer. Suppose a union $U$ of root-to-leaf paths
and $M=2m+2$ selected labels satisfy the attachment and ordering
conditions (i) and (ii) of Lemma~\ref{lem:extract}, using $\ell$ runs.
For any root-to-leaf path $P$, one can retain $m$ labels with those
conditions on $U'=U\cup P$, still using at most $\ell$ runs.
\end{lemma}
\begin{proof}
If $P\subseteq U$, keep any $m$ labels. Otherwise $P\cap U$ is a
prefix of $P$, because $U$ contains the ancestors of all its
vertices. Its last vertex $v$ has a child in $U$ along an old
path and a child outside $U$ along $P$, so $v$ is a position of $U$.
The next edge of $P$ enters the side subtree $X$ at $v$, making
$v$ a branching vertex of $U'$. Every new vertex lies in $X$.
Discard the unique selected label in $X$ if there is one, including
all its occurrences outside $X$. This leaves the new positions
unoccupied and the new endpoint unselected. Every remaining
selected leaf still attaches at its old position, which gives
condition (i).

Among the old chains, only the one through $v$ can split. At most
one run has remaining positions on both sides of $v$, because the
runs are disjoint intervals of occupied positions. If a run crosses,
at most one of its consecutive groups straddles $v$.
Figure~\ref{fig:insert-path} shows how this can happen at an
unoccupied position. Discard that group's label if present.
This leaves at least $M-2$ labels, each with a group in the
crossing run entirely on one side. Keep the labels from the side
with at least half the groups. There are at least $(M-2)/2=m$
such labels. If no run crosses, we may keep all the remaining
labels.

Restrict each old run to the kept labels. This deletes whole
groups, so the surviving groups remain consecutive and occur in
the restricted common order or its reverse. Every restricted run
lies in one chain of $U'$ and no new position is occupied.
This gives condition (ii) with at most $\ell$ runs. We can discard
further labels to retain exactly $m$.
\end{proof}

\begin{figure}[!htbp]
\centering
\begin{tikzpicture}[
  old path/.style={draw=MidnightBlue,line width=1pt},
  new edge/.style={draw=BrickRed,line width=1pt,dashed},
  side edge/.style={draw=black!65,line width=0.45pt},
  leaf/.style={draw=black!65,inner sep=2pt,rounded corners=2pt,
    minimum width=6mm,fill=white}
]
  \draw[old path] (0,0) -- (6.6,0);
  \foreach \column/\lab in {0/1,1/2,3/2,4/3,5/4} {
    \coordinate (p\column) at ({1.1*\column},0);
    \fill[MidnightBlue] (p\column) circle[radius=1.7pt];
    \node[leaf] (leaf\column) at ({1.1*\column},0.72) {$\lab$};
    \draw[side edge] (p\column) -- (leaf\column);
  }
  \node[below,font=\small] at (0,0) {root};
  \node[leaf,right] at (6.6,0) {$c$};
  \draw[new edge] (2.2,0) -- (2.2,-0.72);
  \node[leaf,below] at (2.2,-0.72) {$c'$};
  \fill[MidnightBlue] (2.2,0) circle[radius=1.7pt];
  \node[above,font=\small] at (2.2,0) {$v$};
\end{tikzpicture}
\caption{The solid horizontal path is $U$, read from left to right.
The prescribed path follows $U$ to $v$ and takes the dashed edge
to the unselected leaf $c'$. Before insertion, $v$ is unoccupied
and the occupied labels $1,2,2,3,4$ make one run. The group labelled
$2$ straddles the split at $v$. Discarding label $2$ leaves label $1$
on one side and labels $3,4$ on the other.}
\label{fig:insert-path}
\end{figure}

\subsection{Matrix representation and concentration}

There are two steps. We express the contribution of each run as
a product of $2\times2$ matrices. Then we combine the runs into
one product in which the $i$-th factor depends only on $y_i$.
For a linear functional $\Lambda$ on matrices over $L$, write
$\Lambda(M(y))$ for the polynomial obtained by applying $\Lambda$
to each coefficient matrix of $M(y)$.

\begin{lemma}[Matrix representation]\label{lem:matrix}
Let $L$ be a field and let $F$ be an arithmetic formula over a subfield
of $L$. Choose $m\ge1$ distinct variables $x_{j_1},\ldots,x_{j_m}$
occurring in $F$, in that order. Count every occurrence of a chosen
variable as a selected leaf. Suppose a union $U$ of root-to-leaf
paths satisfies the attachment and ordering conditions (i) and (ii)
of Lemma~\ref{lem:extract}, with $\ell$ runs.
Replace each occurrence of $x_{j_i}$ by $c_i+y_i$, with $c_i\in L$
and $y_1,\ldots,y_m$ distinct indeterminates. Replace each other variable
leaf by an element of $L$, and let $g\in L[y_1,\ldots,y_m]$ be the
resulting polynomial. Assume that at every multiplication gate at a
position of $U$, its side subtree evaluates nonzero at $y=0$.
Then, for $w=2^\ell$, there are matrices
$D_i(y_i)\in L[y_i]^{w\times w}$ with $D_i(0)$ invertible, and an
$L$-linear functional $\Lambda$ on $L^{w\times w}$ such that
\[
 g=\Lambda\bigl(D_1(y_1)\cdots D_m(y_m)\bigr).
\]
\end{lemma}

\begin{proof}
\emph{An affine map at each position.}
Use the replacements in the statement throughout. A position $v$
has one child in $U$ and one that roots a side subtree. Write
$\varphi$ for the value from the child in $U$ and $h_v$ for the
polynomial of the side subtree. The gate at $v$ sends $\varphi$
to $\varphi+h_v$ or $h_v\varphi$.
At an unoccupied position, every leaf of the side subtree has a
scalar value, so $h_v\in L$. At a position belonging to $x_{j_i}$,
the only selected variable in the side subtree is $y_i$. Hence
$h_v\in L[y_i]$. The two affine maps act on the column
$(\varphi,1)^{\mathsf T}$ by left multiplication by
\[
 \Gamma_v=\begin{pmatrix}1&h_v\\0&1\end{pmatrix}
 \qquad\text{or}\qquad
 \Gamma_v=\begin{pmatrix}h_v&0\\0&1\end{pmatrix}.
\]
At $y=0$ the addition matrix has determinant $1$, and the
multiplication matrix has determinant $h_v(0)$. Thus both are
invertible at $0$ by the hypothesis on the side subtrees.

\emph{The product for a run.}
The \emph{segment} of a run starts at its first occupied position
and ends at its last. It includes the unoccupied positions between
them. These segments are disjoint and cover all occupied
positions. The input to a segment comes from below, so the
bottom matrix acts first. Writing the factors in top-to-bottom
order gives the matrix product for this composition. At run $j$
it has the form
\[
 \begin{pmatrix}a_j&b_j\\0&1\end{pmatrix}.
\]
It sends the value $\varphi$ from below the segment to
$a_j\varphi+b_j$ at the top.

Cut the segment at the start of each group. Each piece consists
of the group's positions, any unoccupied positions between them,
and any unoccupied positions before the next group. The last
piece ends at the last occupied position. Write $Q_{j,i}$ for
the top-to-bottom product of the matrices in the piece belonging
to $x_{j_i}$. Each occupied position in this piece depends only
on $y_i$, and every other position contributes a constant
matrix. Thus $Q_{j,i}$ is a polynomial matrix in $y_i$ alone,
and $Q_{j,i}(0)$ is invertible.
If run $j$ follows the common order, set $A_{j,i}=Q_{j,i}$. If it follows
the reverse order, set $A_{j,i}=Q_{j,i}^{\mathsf T}$. In the latter case,
transposing the segment product reverses the order of its factors. Thus
in both cases
\[
 R_j:=A_{j,1}(y_1)\cdots A_{j,m}(y_m)=
 \begin{cases}
   \begin{pmatrix}a_j&b_j\\0&1\end{pmatrix},
      &\text{common order},\\[6pt]
   \begin{pmatrix}a_j&0\\b_j&1\end{pmatrix},
      &\text{reverse order}.
 \end{cases}
\]
For example, the right-hand run of Figure~\ref{fig:two-runs} gives
$Q_{j,3}Q_{j,2}Q_{j,1}$ in top-to-bottom order. Taking the
transpose puts the transposed factors in the order $1,2,3$.

\emph{Combining the affine maps.}
Replace the segment for run $j$ by a single vertex applying
$\varphi\mapsto a_j\varphi+b_j$ to the value coming from below.
All positions left outside the segments are unoccupied, so they
apply affine maps with coefficients in $L$. A branching vertex
still adds or multiplies its two inputs. Each endpoint contributes
a scalar in $L$ because every selected leaf lies outside $U$.

Replace the slope and intercept of each run $j$ by two independent
indeterminates $\ba_j,\bb_j$. Let $\Phi$ be the polynomial at the
root in these new indeterminates. Its total degree in each pair
$(\ba_j,\bb_j)$ is at most one. To see this, work from the leaves up.
A scalar affine map preserves the degree bound. The input below
the vertex for run $j$ contains neither $\ba_j$ nor $\bb_j$,
so the map $\varphi\mapsto\ba_j\varphi+\bb_j$ has degree at most
one in the new pair and preserves the bounds for the other pairs.
At a branching vertex the two child subtrees use disjoint sets of
pairs, because each run now contributes a single vertex. Their
sum and product therefore preserve the degree bounds. Substituting
$\ba_j=a_j$ and $\bb_j=b_j$ recovers $g$.

\emph{Taking the Kronecker product.}
Each monomial of $\Phi$ uses at most one of $\ba_j,\bb_j$ for each run
$j$. After substitution, its factor for run $j$ is $a_j$, $b_j$, or $1$,
all entries of $R_j$. For example, if run~1 is immediately above run~2
and their input is $\xi\in L$, the output is
\[
 a_1(a_2\xi+b_2)+b_1
 =\xi(a_1a_2)+a_1b_2+b_1\cdot1.
\]
Each term on the right uses one entry from each of $R_1,R_2$.
In general, the Kronecker product $R_1\otimes\cdots\otimes R_\ell$
has rows and columns indexed by tuples in $\{1,2\}^\ell$. The entry
at row $(p_1,\ldots,p_\ell)$ and column $(q_1,\ldots,q_\ell)$ is
$\prod_j (R_j)_{p_j,q_j}$. Thus for each monomial of $\Phi$,
choose the entry of $R_j$ that represents its contribution
from run $j$. Use the entry $1$ if the monomial contains neither
indeterminate of that run. The monomial after substitution equals
the corresponding entry of the Kronecker product. Taking these
entries with the coefficients from $\Phi$ defines the linear
functional $\Lambda$ with
$g=\Lambda(R_1\otimes\cdots\otimes R_\ell)$.

The factors of every $R_j$ are now in the same variable order.
The Kronecker product identity
$(X\otimes Y)(X'\otimes Y')=(XX')\otimes(YY')$ therefore groups
all factors for a given variable into a single matrix $D_i$.
\[
 R_1\otimes\cdots\otimes R_\ell
   =D_1(y_1)\cdots D_m(y_m),\qquad
 D_i(y_i)=\bigotimes_{j=1}^\ell A_{j,i}(y_i).
\]
Each $D_i$ is a $2^\ell\times2^\ell$ matrix. At zero its inverse
is $\bigotimes_{j=1}^\ell A_{j,i}(0)^{-1}$ by the same product
identity. The size bound depends on the number of runs, so the
extra path in Lemma~\ref{lem:insert} does not increase it.
\end{proof}

The following argument bounds the smallest support of a nonzero
coefficient after applying a linear functional to the matrix product.
It is the one-variable-per-factor case of the block concentration
lemma of Agrawal, Gurjar, Korwar and
Saxena~\cite[Lemma~26 in the author version, with $\ell=w^2$]{AGKS}.

\begin{lemma}[Concentration for invertible factors]
\label{lem:concentration}
Let $L$ be a field, let $w\ge1$ be an integer, let $y_1,\ldots,y_m$
be distinct variables, and let
$D=D_1(y_1)\cdots D_m(y_m)$ with $D_i(y_i)\in L[y_i]^{w\times w}$ and
$D_i(0)$ invertible for every $i$. Let $\Lambda$ be an $L$-linear
functional on $L^{w\times w}$. If $\Lambda(D)\ne0$, then $\Lambda(D)$ has a
monomial with nonzero coefficient whose support has fewer than $w^2$
variables.
\end{lemma}

\begin{proof}
\emph{Normalize the constants.}
Put $C_0=I_w$ and $C_i=D_1(0)\cdots D_i(0)$ for $1\le i\le m$. Since all the
$C_i$ are invertible, we can set
$B_i(y_i)=C_{i-1}D_i(y_i)C_i^{-1}$. In the product, successive
$C_i^{-1}$ and $C_i$ cancel, giving
\[
 B_i(0)=I_w,\qquad B_1(y_1)\cdots B_m(y_m)=DC_m^{-1}.
\]
Use the functional $\widetilde\Lambda(X)=\Lambda(XC_m)$ to recover
the original scalar polynomial from the normalized product.

\emph{Use a linear dependence among prefix products.}
Choose a monomial $y^e=y_1^{e_1}\cdots y_m^{e_m}$ with nonzero
coefficient in $\Lambda(D)$ and with the smallest number $u$ of
variables. Write its support as $\{i_1<\cdots<i_u\}$. Each variable
$y_i$ occurs only in its factor $B_i$, so the coefficient of $y^e$
in the matrix product is obtained by taking the coefficient of
$y_i^{e_i}$ from each $B_i$ and multiplying in order. The factors
with $e_i=0$ contribute identities. Write $M_j$ for the coefficient
chosen from $B_{i_j}$, so the coefficient of $y^e$ in $\Lambda(D)$
is $\widetilde\Lambda(M_1\cdots M_u)$.

If $u\ge w^2$, the $u+1$ prefix products $P_0=I_w$ and
$P_j=M_1\cdots M_j$ for $1\le j\le u$ are linearly dependent
in the $w^2$-dimensional matrix space. Choose the first $P_d$
in the span of its predecessors. Since $P_0\ne0$, we have $d\ge1$,
and $P_d=\sum_{c<d}\alpha_cP_c$ for
some scalars $\alpha_c$. Multiplying on the right by the
remaining factors gives
\[
 M_1\cdots M_u=\sum_{c<d}\alpha_c
   M_1\cdots M_c\,M_{d+1}\cdots M_u.
\]
An empty product is the identity. The matrix multiplying
$\alpha_c$ is the coefficient matrix of the monomial obtained
from $y^e$ by setting the exponents of
$y_{i_{c+1}},\ldots,y_{i_d}$ to zero. Indeed, the missing factors
are replaced by identity constant terms and the other factors
remain in order. This monomial uses fewer than $u$ variables,
so $\widetilde\Lambda$ vanishes on its coefficient matrix.
The displayed relation would force it to vanish on
$M_1\cdots M_u$ as well, which is impossible.
\end{proof}

\section{Small witnesses after a shift}\label{sec:support}

\begin{definition}\label{def:anchor}
Let $F$ be a formula over $K$ in the variables $x_1,\ldots,x_n$, and let
$E$ be an extension field of $K$. An \emph{anchor} for $F$ is a point
$\sigma\in E^n$ at which the polynomial of every proper subformula
of $F$ has a nonzero value.
\end{definition}

For the polynomial $f$ computed by $F$, let $f(\sigma+z)$ be the
polynomial in independent indeterminates $z_1,\ldots,z_n$ obtained
by setting $x_i=\sigma_i+z_i$. We identify the support of a monomial
with the indices of the increments with positive exponent. The
constant term is $f(\sigma)$, which may vanish because the anchor
condition concerns only proper subformulas.

For $k\ge1$, let $N(t,M)$ be the number of labels that suffices
in Lemma~\ref{lem:extract} to retain $M$ labels when each occurs
$t$ times. Use its explicit value to define
\begin{equation}\label{eq:support-bound}
\begin{aligned}
 m&=4^k,\
 H(k)&=k\max_{1\le t\le k}N(t,m),\
 h_k&=k\max_{1\le t\le k}N(t,2m+2).
\end{aligned}
\end{equation}
Both thresholds are computable from $k$. With at most $k$ runs,
Lemma~\ref{lem:matrix} gives matrices of size at most
$2^k\times2^k$, so the dimension bound in
Lemma~\ref{lem:concentration} is at most $4^k$. This is why we
retain $m=4^k$ variables. To add a prescribed path and still
retain $m$, Lemma~\ref{lem:insert} starts with $2m+2$.

\begin{lemma}[Support at an anchor]\label{lem:witness}
Let $F$ be a read-$k$ formula over $K$ computing a nonzero polynomial
$f$. If $\sigma$ is an anchor over an extension field $E$ of $K$, then
$f(\sigma+z)$ has a monomial with nonzero coefficient whose support has
fewer than $H(k)$ variables.
\end{lemma}

\begin{lemma}[Support away from one path]\label{lem:weak}
Let $F$ be a read-$k$ formula over $K$ computing a nonzero polynomial
$f$. Let $P$ be a root-to-leaf path in $F$. If every subformula whose
root lies outside $P$ has nonzero value at $\sigma\in E^n$, where
$E$ is an extension of $K$, then $f(\sigma+z)$ has a monomial with
nonzero coefficient whose support has fewer than $h_k$ variables.
\end{lemma}

In either lemma, fix $x_i=\sigma_i$ outside the support of the
witness monomial. Equivalently, set the corresponding increments
to zero. The monomial keeps its coefficient, so the restriction
is nonzero as a polynomial. For an empty support the restriction
is the nonzero constant $f(\sigma)$.

\begin{proof}[Proof of Lemmas~\ref{lem:witness} and~\ref{lem:weak}]
\emph{Restrict to a minimal support.}
The coefficient embedding $K\hookrightarrow E$ preserves
nonvanishing, and the translation $x_i=\sigma_i+z_i$ is invertible
over $E$. Thus $f(\sigma+z)\ne0$. Choose a monomial with nonzero
coefficient whose support $S$ is minimal under inclusion. Set
$z_i=0$ outside $S$ and denote the resulting polynomial by $g$.
This deletes exactly the monomials involving an increment outside
$S$. The chosen monomial survives, and every surviving monomial
has support exactly $S$ by minimality. Hence
\[
 g\ne0
 \qquad\text{and}\qquad
 \prod_{i\in S} z_i\ \text{divides }g.
\]

\emph{Select variables to read along paths.}
Set $M=m$ in the anchor case and $M=2m+2$ in the one-path case.
Suppose $|S|\ge k\max_{1\le t\le k}N(t,M)$, the threshold for the
case at hand. For each $i\in S$, the formula contains at least
one leaf labelled $x_i$, since an absent variable would give no
increment $z_i$ in the shifted polynomial. The read bound gives
at most $k$ such leaves. Group the indices in $S$ by their
occurrence counts. For some $t\in\{1,\ldots,k\}$, at least
$|S|/k\ge N(t,M)$ labels occur exactly $t$ times.

Mark all occurrences of these labels and apply
Lemma~\ref{lem:extract} to select $M$ of them. In the one-path
case, use Lemma~\ref{lem:insert} to add $P$ and retain $m$ labels.
Write $U$ for the resulting union of paths and
$J=\{j_1,\ldots,j_m\}\subseteq S$ for the retained labels in their
common order. The number $\ell$ of runs is at most $t\le k$
in both cases, and $P\subseteq U$ in the one-path case.

\emph{View the other increments as coefficients.}
Put $R=E[z_i:i\in S\setminus J]$ and let $L$ be its fraction
field. We view $g$ as a polynomial in $z_j$ for $j\in J$, first
with coefficients in $R$ and then with coefficients in $L$.
The inclusion $R\hookrightarrow L$ is injective, so $g$ remains
nonzero and divisible by $\prod_{j\in J}z_j$.

In Lemma~\ref{lem:matrix}, take $y_a=z_{j_a}$ and
$c_a=\sigma_{j_a}$ for $1\le a\le m$. At leaves labelled $x_i$
outside this selection use the scalar $\sigma_i+z_i\in L$ if
$i\in S\setminus J$, or $\sigma_i\in L$ if $i\notin S$.
These substitutions give $g$.

Consider a multiplication gate at a position of $U$. Setting
$y=0$ in the substituted polynomial of its side subtree
gives an element of $R$. Setting the remaining increments
to zero in that polynomial gives the original side subtree's
value at $\sigma$. This value is nonzero in the anchor case
because the side subtree is proper, and in the one-path case
because its root lies outside $U$ and hence outside $P$. Thus
the side subtree at $y=0$ is nonzero in $R$ and in $L$, as
required by Lemma~\ref{lem:matrix}.

\emph{Apply the dimension bound.}
Lemma~\ref{lem:matrix} writes $g=\Lambda(D_1(y_1)\cdots D_m(y_m))$
with $w\times w$ matrices, where $w=2^\ell$ and $\ell\le k$.
Each $D_a(0)$ is invertible. Lemma~\ref{lem:concentration} now
gives a monomial with nonzero coefficient using fewer than
$w^2\le 4^k=m$ of the $y$ variables. On the other hand,
divisibility by $y_1\cdots y_m$ requires every monomial with
nonzero coefficient to use all $m$ variables. The contradiction
proves the claimed bound on $|S|$ in each case.
\end{proof}

\paragraph{Example in positive characteristic.}
Take $e=4$ in characteristic two or $e=3$ in characteristic three,
and let $b$ be a nonnegative integer. For distinct variables
$x,y,u_1,\ldots,u_b$,
use the read-$e$ formula
\[
            f=(x^e-y^e)u_1\cdots u_b
\]
Build the two powers as products of $e$ variable leaves. Form the
difference by multiplying $y^e$ by the scalar $-1$ and adding
$x^e$, then multiply successively by $u_1,\ldots,u_b$.
At the all-ones point the difference and all its successive
products with the $u_j$ vanish. These gates lie on a single path,
which can be continued to any leaf below the difference. Every
other gate has value $1$ or $-1$ at this point, so every subtree
rooted off the path has a nonzero value. Thus the hypothesis of
Lemma~\ref{lem:weak} holds even for a path containing arbitrarily
many vanishing gates.

In characteristic $p$, raising to a power of $p$ gives
$(1+z)^e=1+z^e$ for the chosen $e$. The shifted polynomial is
\[
 (z_x^e-z_y^e)\prod_{j=1}^b(1+z_{u_j}).
\]
The term $z_x^e$ uses only the increment in $x$, although its
total degree is $e$. This example has no terms of total degree one.

\section{The white-box identity test}\label{sec:algorithm}

\paragraph{Input and degree bounds.}
The input is a list of the $s$ nodes of a formula tree. Each internal
node lists its operation and its two child indices. The $n\le s$
distinct variable labels are indexed by $1,\ldots,n$. Counting the
leaves of each label checks the read bound. If a gate also applies
$u\mapsto\alpha u+\beta$ to its output $u$, implement this by adding
a multiplication by the scalar leaf $\alpha$ and a sum with the
scalar leaf $\beta$. This adds at most four nodes per original node
and preserves the read bound.

Every monomial with nonzero coefficient at a node has total degree
at most the number of variable leaves in its subtree. Its exponent
in $x_i$ is at most the number of those leaves labelled $x_i$.
At a sum, a surviving monomial comes from at least one summand. At a
product, its exponents arise by adding those of two child monomials.
The bounds therefore follow by induction from the leaves. In
particular, every input subformula has total degree at most $s$ and
degree at most $k$ in each variable.

Write $f_v$ for the polynomial at node $v$ of the input tree. We
decide whether each $f_v$ is zero, working from the leaves up.
At any stage we keep one point $\sigma$ where every polynomial
already certified as nonzero has a nonzero value. Before testing
the current subformula, we simplify it using the earlier zero
decisions. Each proper subformula that remains is then nonzero
at $\sigma$. This is the anchor condition for applying
Lemma~\ref{lem:witness} with $H=H(k)$ from~\eqref{eq:support-bound}.

\paragraph{Evaluation grids.}
The searches below need grids of distinct scalars, even when
$K$ is small. Adjoin an indeterminate $T$ and use the field
$E=K(T)$ of rational functions in $T$. The map
$K[x_1,\ldots,x_n]\hookrightarrow E[x_1,\ldots,x_n]$ is injective,
so a nonzero evaluation over $E$ proves nonvanishing over $K$.
The algorithm starts with coordinates in $K[T]$, and all subsequent
updates and evaluations use ring operations there.

For a nonnegative integer with binary expansion
$a=\sum_j\varepsilon_j2^j$, define $\psi(a)=\sum_j\varepsilon_jT^j$,
using the elements $0,1$ of $K$ for the digits. For $d\ge1$ let
\[
 \cG_d=(\psi(0),\psi(1),\ldots,\psi(d-1)).
\]
For example, $\cG_5=(0,1,T,1+T,T^2)$. Since $0\ne1$ in $K$,
distinct binary expansions give distinct polynomials over every
field. A term $T^j$ in $\psi(a)$ has $2^j\le a<d$, so each grid
entry has degree at most $\lfloor\log_2 d\rfloor$ in $T$. We use
$\cG_{k+1}$ for coordinate increments and
$\Theta=\cG_{s^2+1}$ for update parameters.

\begin{lemma}[Product grid]\label{lem:product-grid}
Let $g\in E[z_1,\ldots,z_\ell]$ be nonzero over a field $E$ and
let $d_i$ be a nonnegative integer that bounds its degree in $z_i$.
If $A_i\subseteq E$ has at least $d_i+1$ elements for each $i$,
then $g$ is nonzero at some point of $A_1\times\cdots\times A_\ell$.
\end{lemma}

\begin{proof}
For $\ell=0$ the product grid consists of the empty tuple, and $g$
is a nonzero constant. For $\ell>0$ view $g$ as a polynomial in
$z_\ell$ with coefficients in the other variables. Choose a nonzero
coefficient. Its degrees in the other variables are bounded by
$d_1,\ldots,d_{\ell-1}$, so induction gives an assignment from
the first $\ell-1$ grid sets at which the coefficient is nonzero.
The chosen coefficient is nonzero at that assignment, so the
resulting univariate polynomial is nonzero. It has at most
$d_\ell$ roots. Since $|A_\ell|\ge d_\ell+1$, a choice from
$A_\ell$ completes the desired point.
\end{proof}

\paragraph{Algorithm.}
Set $\eta=\min(n,H-1)$, the largest number of coordinates we will
vary in one trial, and start at $\sigma=0\in K[T]^n$. We compute
$\eta$ as described in Section~\ref{sec:running-time}. Visit each
node after its children, taking the children in increasing order
of their input indices. For each processed node $u$, record a
zero or nonzero decision for $f_u$. On a nonzero decision, also
store a simplified formula $F_u$ that computes it.

\begin{enumerate}[label=\arabic*.]
\item \emph{Simplify the current node.}
If $v$ is a zero constant leaf, record zero and advance to the next
node without changing $\sigma$. For any other leaf, take $F$ to be
that leaf. At an internal node with children $v_1,v_2$ and operation
$\circ$, use their recorded decisions.
\begin{itemize}
\item At a product with a child certified zero or a sum with both
children certified zero, record zero and advance to the next node.
\item At a sum with exactly one child $v_c$ marked nonzero, take $F=F_{v_c}$.
\item If both children are marked nonzero, take
$F=F_{v_1}\circ F_{v_2}$, formed by applying the operation at $v$ to the
two stored formulas.
\end{itemize}
In the cases that produce a formula $F$, let $f$ be its polynomial
and proceed to step~2.

\item \emph{Search for a nonzero value.}
Try points $\sigma+\delta$ by changing at most $\eta$ coordinates,
using increments from $\cG_{k+1}$ in those coordinates. Try the
zero increment first. Order the remaining supports by size and
then lexicographically. For a fixed support, try tuples of nonzero
grid entries in lexicographic order. Stop at the first $\delta$
for which $f(\sigma+\delta)\ne0$. If all trials give zero, record
zero and advance to the next node with the current $\sigma$.

\item \emph{Find a point that works for all nonzero nodes so far.}
On the line $\sigma+\lambda\delta$, try the parameters in $\Theta$.
Use the first point at which $f_v$ and every previously certified
nonzero $f_u$ have nonzero values. Make it the new $\sigma$, record
$v$ as nonzero, and store $F_v=F$.
\end{enumerate}
After processing all the nodes, return the decision recorded at the root.

\begin{samepage}
\emph{Example.}
Over $\F_2$, process the leaves $x,y$ of $x+y$ in that order, then
the root. Here $s=3$, $k=1$ and the general threshold $H(1)$ is
greater than $2$ by Remark~\ref{rem:bound}, so $\eta=2$.
The coordinate grid is $\cG_2=(0,1)$ and the parameter list
$\Theta=\cG_{10}$ begins with $0,1,T$. The coordinate order is $x,y$.
\begin{center}
\begin{tabular}{@{}lcccc@{}}
\toprule
Node & Initial $\sigma$ & First successful $\delta$ & First valid $\lambda$ & Updated $\sigma$\\
\midrule
$x$ & $(0,0)$ & $(1,0)$ & $1$ & $(1,0)$\\
$y$ & $(1,0)$ & $(0,1)$ & $1$ & $(1,1)$\\
$x+y$ & $(1,1)$ & $(1,0)$ & $T$ & $(1+T,1)$\\
\bottomrule
\end{tabular}
\end{center}
At each leaf, the first successful increment sets its coordinate
to $1$ and leaves the other coordinate fixed. Then $\lambda=1$
is the first parameter that works. At the root, the first
successful increment gives $(0,1)$.
At that point the sum is $1$ and the previously nonzero leaf
$x$ is $0$. On the update line $(1+\lambda,1)$, the three
node values are $1+\lambda$, $1$, and $\lambda$. The parameter
$0$ fails at the sum and $1$ fails at the leaf $x$. At $\lambda=T$,
all three values are nonzero.
\end{samepage}

\begin{lemma}[Correctness]\label{lem:correct}
The following statements hold after each node is processed.
\begin{enumerate}[label=(I\arabic*)]
\item Every processed node $u$ is certified zero exactly when $f_u=0$.
\item At each node $u$ certified nonzero, $F_u$ computes $f_u$ and is
obtained from the input subformula at $u$ by bypassing gates in favour
of one of their children. Each proper subformula of $F_u$ is a stored
formula $F_{u'}$ for a proper descendant $u'$ certified nonzero.
\item Every $f_u$ certified nonzero evaluates nonzero at $\sigma$.
\end{enumerate}
In particular, the algorithm returns the correct decision.
\end{lemma}

\begin{proof}
The statements are vacuous before we process any node. Suppose
they hold as we begin processing $v$.

\emph{Simplification.}
By (I1), the child decisions in step~1 correctly identify zero
polynomials. A zero constant leaf, a product with a zero factor,
and a sum with two zero summands all give correct zero decisions.
For the remaining cases, $F$ computes $f_v$. At a leaf this is
immediate. At a sum with a single nonzero summand it follows from
$0+g=g$ and (I2) for the retained child. At a retained gate it
follows from (I2) for both children.

By (I2) for the children, $F$ is obtained from the input subtree
at $v$ by bypassing gates. Its leaves are distinct retained
input leaves, so the read bound is preserved. If $F$ is a leaf,
it has no proper subformulas. If it is a stored child formula,
its proper subformulas satisfy (I2) for that child. If the gate
at $v$ is retained, its proper subformulas are the two stored
child formulas and their proper subformulas. In all cases,
each proper subformula is a stored formula of a descendant
already certified nonzero. By (I2) and (I3), it has a nonzero
value at $\sigma$. This makes $\sigma$ an anchor for $F$.

\emph{Sparse search.}
A trial with nonzero value certifies $f_v\ne0$, since $F$ computes
$f_v$. Conversely, if $f_v\ne0$, Lemma~\ref{lem:witness} gives a
support $Y$ with fewer than $H$ variables. In particular
$|Y|\le\eta=\min(n,H-1)$. Setting $z_i=0$ outside $Y$ leaves a
nonzero polynomial. The individual degree bound of $k$ survives
translation and restriction. Lemma~\ref{lem:product-grid} gives an assignment to
those increments from $\cG_{k+1}$ with a nonzero value. Fill the
coordinates outside $Y$ with zeros. Even if some coordinates in
$Y$ are also zero, the resulting increment is among those in
step~2. The product-grid lemma includes the empty support.

\emph{Point update.}
If step~2 finds a successful $\delta$, let $u$ range over $v$ and
all previously certified nonzero nodes. For each of these nodes put
$p_u(Z)=f_u(\sigma+Z\delta)\in E[Z]$. The earlier nodes have
$p_u(0)\ne0$ by (I3), and the current node has
$p_v(1)=f(\sigma+\delta)\ne0$. Hence every $p_u$ is nonzero.
Each has degree at most $s$, since $f_u$ has total degree at most
$s$ and every coordinate of $\sigma+Z\delta$ is affine in $Z$.
There are at most $s$ polynomials, so their roots together exclude
at most $s^2$ values of $Z$. The $s^2+1$ distinct parameters in
$\Theta$ guarantee that step~3 finds one at which all $p_u$
are nonzero. The resulting $\sigma$ satisfies (I3) for the
enlarged set. When $\delta=0$, all $p_u$ are nonzero constants
and the first parameter $\lambda=0$ works.

In a zero case, the decision satisfies (I1) and the earlier stored
formulas and their values still satisfy (I2) and (I3). In a nonzero
case, the successful evaluation certifies (I1), simplification
gives (I2) for $F_v$, and the update gives (I3). Induction now
gives the correct decision at the root.
\end{proof}

\subsection{Running time}\label{sec:running-time}

\emph{Computing the search radius.}
Let $C=n+1$ and write $[a]_C=\min(a,C)$ for a nonnegative integer $a$.
The search uses $\eta=[H]_C-1$. Computing this value requires
only arithmetic capped at $C$, even though $H$ contains towers
of exponents. For a sum or a maximum, an operand at least $C$
already forces the result to reach $C$. For a product, a factor
at least $C$ forces the product to reach $C$ unless the other
factor is zero, in which case both products are zero. Thus capping
the operands of a sum, product or maximum preserves the capped
result. Also $[2^a]_C=[2^{[a]_C}]_C$, since $a\ge C$ implies
$2^a\ge C$.

For each $1\le t\le k$, compute $\beta,\rho,\gamma$ and the
exponent $\mu$ of~\eqref{eq:path-threshold} at $m=4^k$.
These four constants depend only on $k,t$. Use repeated
squaring with capped products to compute
$[\nu]_C=[(\gamma+1)^\mu]_C$, then compute
$[N_0]_C=[(\beta+1)\rho\nu]_C$. Apply $a\mapsto[2^a]_C$
to $[N_0]_C$ a total of $t$ times to obtain $[N(t,m)]_C$.
Finally take the capped maximum over $t$ and multiply by $k$
with capping, as in~\eqref{eq:support-bound}.

To compute $[2^a]_C$, start with $1$ and use capped doublings
until $a$ doublings have been made or the value reaches $C$.
This uses at most $\lceil\log_2 C\rceil$ doublings, including
the case $C=1$ where no doubling is needed. There are at most
$\sum_{t=1}^k t$ capped power operations, and the preliminary
constants depend only on $k$. Computing $\eta$ therefore uses
$O_k(\log(n+2))$ operations on integers of $O_k(\log(n+2))$ bits.

\emph{Number of trials.}
An increment with $j$ nonzero coordinates is specified by the
choice of those coordinates and one of $k$ nonzero grid entries
for each. The number of possible increments at a node is thus
\[
 S_\eta=\sum_{j=0}^{\eta}\binom{n}{j}k^j
 \le (nk+1)^\eta \le (sk+1)^{H-1}
\]
For the first inequality, encode an increment by its increasing
list of nonzero coordinates paired with their grid values and
pad the list to length $\eta$ with a dummy symbol. Each slot has
$nk+1$ possibilities. The second inequality uses $n\le s$ and
$\eta\le H-1$. Step~3 tests at most $s^2+1$ parameters per node,
so there are at most $s(S_\eta+s^2+1)$ trials altogether.

A trial in step~2 evaluates $F$, which has at most $s$ nodes.
It suffices to store one root pointer per nonzero input node.
A bypassed gate reuses the stored root pointer of its retained
child. A retained gate uses two pointers to the stored child
formulas. These formulas lie in disjoint input subtrees, so
evaluating $F$ visits at most $s$ nodes. A trial in step~3
evaluates the full input tree once and tests the values of the
required nodes. Forming either kind of trial point costs at
most $2n$ ring operations. In all, a trial costs at most $3s$
additions and multiplications in $K[T]$ and at most $s$ zero
tests there. Step~1 separately uses at most $s$ zero tests for
constant leaves over the entire run.

\emph{Cost in $K$.}
Let
\[
 \Delta=\lfloor\log_2(k+1)\rfloor+\lfloor\log_2(s^2+1)\rfloor .
\]
Each product $\lambda\delta_i$ has degree at most $\Delta$ by
the grid bounds. The anchor coordinates start at zero and
are updated only by adding such products. Addition keeps the
maximum degree bound, so every anchor and every trial point
has coordinate degrees at most $\Delta$. Since every input or
simplified subformula has total degree at most $s$, its value
at a trial point has degree at most $s\Delta$ in $T$.
The coefficient lists have length at most $s\Delta+1$.
Schoolbook multiplication uses a quadratic number of
operations in this length, and addition and zero testing take
at most linear work. Thus any such ring operation or zero test
uses $O((s\Delta+1)^2)$ base-field operations and zero tests.
The total cost in $K$ is bounded by
\[
 O\bigl(s^2(S_\eta+s^2+1)(s\Delta+1)^2\bigr).
\]

The other operations also cost polynomial time per trial.
A traversal supplies the node order. Step~2 enumerates a support
as an increasing tuple of variable indices and uses one counter
from $1$ to $k$ per nonzero coordinate. Step~3 uses a single
parameter index up to $s^2$. These indices generate grid
entries from their binary digits. Store the input and root
pointers, the current and trial points, and the node values for
one trial. There are $O(s)$ node records, at most $s$ node values
of length $s\Delta+1$, and $O(n)$ point coordinates. Polynomial
arithmetic can reuse scratch space of length $O(s\Delta+1)$.
The resulting addresses, enumeration indices and coefficient-list
indices use $O_k(\log(s+1))$ bits.

Since $H$ depends only on $k$ and $\Delta=O_k(\log(s+1))$, both step
counts fit $(s+1)^{c_k}$ for a suitable $c_k$. Over $\F_2$ each
coefficient occupies one bit and each field operation or zero test
has constant bit cost. The remaining operations use polynomial time
on the stored bit strings, even if a memory access is implemented
by scanning the polynomial-size workspace. Since the input has at
least $s$ bits, the total time is polynomial in the input bit
length. This completes the proof of Theorem~\ref{th:white}.

\section{The black-box identity test}\label{sec:black}

Let $n,k\ge1$ and put $D=kn$. The \emph{weight} of a formula is the
number of its variable leaves, counted with multiplicity. A read-$k$
formula in $n$ variables has weight at most $D$. By the degree bounds
in Section~\ref{sec:algorithm}, its polynomial has total degree at most
its weight and degree at most $k$ in each variable.

\paragraph{Evaluation model.}
The algorithm receives $n,k$ and an oracle that accepts queries over
an evaluation field $E\supseteq K$ with at least
\[
 B=\max\{n,D+1,D(n-1)+1\}
\]
accessible distinct scalars. On a query $a\in E^n$, the oracle returns
$f(a)\in E$ using the coefficient embedding $K\hookrightarrow E$.
We count one unit per oracle call and per field operation or zero test
in $E$. We also count bit operations on integer parameters and grid
indices. The setup below describes ways to obtain the required scalars.

For example, $x(x+1)$ is a nonzero read-two polynomial over $\F_2$
that vanishes at both base-field points. Adjoin a root $\alpha$ of
the irreducible polynomial $T^2+T+1$ over $\F_2$ to obtain $\F_4$.
The polynomial $x(x+1)$ takes the value
$\alpha(\alpha+1)=1$ at $x=\alpha$. This illustrates why the oracle may
need to accept queries over an extension field.

\subsection{The generator and its coordinate restrictions}

Fix distinct scalars $a_1,\ldots,a_n\in E$, which we call tags. For
$1\le i\le n$ let
\[
 L_i(U)=\prod_{\substack{1\le b\le n\\b\ne i}}\frac{U-a_b}{a_i-a_b}.
\]
The empty product is $1$. Thus $\deg L_i\le n-1$ and $L_i(a_b)$
is $1$ if $i=b$ and $0$ otherwise.
The Shpilka--Volkovich generator~\cite{SV} with $r\ge1$ pairs of
parameters $(u_j,v_j)$ is defined by
\begin{equation}\label{eq:generator}
       (\SV_r)_i=\sum_{j=1}^r v_j L_i(u_j),
       \qquad 1\le i\le n.
\end{equation}
Each pair $(u_j,v_j)$ contributes a vector. Setting the
\emph{selector} $u_j$ to $a_i$ makes the \emph{amplitude} $v_j$
appear in coordinate $i$ alone. For example, for $n=3$ and $r=2$,
setting $(u_1,u_2)=(a_1,a_3)$ gives $(v_1,0,v_2)$.
In general, a block of $b$ pairs can supply independent increments
on any set of at most $b$ coordinates. Assign one pair to each
chosen coordinate and set the remaining amplitudes to zero.

\subsection{Hitting property and scalar queries}

\begin{proof}[Proof of Theorem~\ref{th:black}]
\emph{Induction on the weight bound.}
Keep $n,k,E$ and the tags fixed. For $j\ge0$ put $G_j=\SV_{1+jh_k}$,
where $h_k$ is given by~\eqref{eq:support-bound}. We claim that
$f(G_j)$ is a nonzero polynomial over $E$ whenever $f\ne0$ has
a read-$k$ formula of weight at most $2^j$. For $j=0$, the weight
bound is one. A nonzero constant stays nonzero under substitution.
If $f$ is nonconstant, it is affine in one variable $x_i$ with
nonzero linear coefficient. Setting the sole selector to $a_i$
then gives that same affine polynomial in the amplitude.

For $j\ge1$, choose a formula for $f$ of weight at most $2^j$.
Starting from the nonzero root, retain both children of each
product because a nonzero product has two nonzero factors.
At a sum with a zero child, replace the sum by its nonzero child.
At a sum with two nonzero children, retain both. Recursing on the
retained children gives a formula for $f$ in which every subformula
is nonzero. Its leaves come from the original tree, so it still
has weight at most $2^j$ and satisfies the read bound. This
simplification and the path choice below are used only in the proof.

\emph{A common symbolic point for the smaller subformulas.}
Start at the root and follow a child of maximum weight at each
internal node, ending at a leaf. The sibling of each chosen child
has weight at most half its parent's weight, hence at most
$2^{j-1}$. Every subformula rooted off the path lies in one of
these sibling subtrees, so it also has weight at most $2^{j-1}$.
By induction, each such subformula gives a nonzero polynomial
when composed with $G_{j-1}$.

Write $\boldsymbol t$ for all the parameters of $G_{j-1}$ and put
$\sigma=G_{j-1}(\boldsymbol t)$. Since $E[\boldsymbol t]$ embeds
in its fraction field $E(\boldsymbol t)$, evaluating each off-path
subformula at $\sigma$ gives a nonzero element of that field.
Thus $\sigma\in E(\boldsymbol t)^n$ satisfies the hypothesis
of Lemma~\ref{lem:weak} for the chosen path.

\emph{A new block for the witness coordinates.}
By Lemma~\ref{lem:weak}, $f(\sigma+z)$ has a monomial with
nonzero coefficient supported on a set $J$ of fewer than $h_k$
coordinates. Setting $z_i=0$ for $i\notin J$ preserves that
coefficient. Take $h_k$ new parameter pairs, disjoint from
$\boldsymbol t$. Assign one pair to each $i\in J$ by setting
its selector to $a_i$ and taking its amplitude to be $z_i$.
Set all remaining amplitudes to zero. Over $E(\boldsymbol t)$
this gives the specialization
\[
 f(G_{j-1}+\SV_{h_k})
 \quad\longmapsto\quad
 \left.f(\sigma+z)\right|_{z_i=0\ \text{for }i\notin J}.
\]
The result is nonzero. If $J$ is empty, all new amplitudes are
zero and the result is the nonzero value $f(\sigma)$. Since a
specialization of the zero polynomial is zero, the original
composition is nonzero. By~\eqref{eq:generator}, the two blocks
together give $G_j$. This proves the induction claim. Taking
$j=\lceil\log_2 D\rceil$ gives $f(\SV_r)\ne0$ for every nonzero
polynomial in the class.

\emph{From formal parameters to scalar queries.}
Each coordinate of $\SV_r$ has degree at most $n-1$ in each
selector $u_j$ and at most one in each amplitude $v_j$. Substituting
these coordinates into a monomial of total degree at most $D$
gives degree at most $D(n-1)$ in each selector and at most $D$ in
each amplitude. These bounds therefore hold for $f(\SV_r)$.

Choose $D(n-1)+1$ distinct values for the selectors and $D+1$
distinct values for the amplitudes. Enumerate the product grid and
query $f$ at the image of each tuple. If $f\ne0$,
Lemma~\ref{lem:product-grid} guarantees a nonzero query result.
If $f=0$, every query returns zero. The test therefore declares
identity exactly when all queries return zero. The grid has $Q$
tuples as in~\eqref{eq:queries}, and its image has at most $Q$ points
because some tuples may give the same query point.

\emph{Setup and cost.}
A list of $B$ distinct elements of $E$ suffices for the tags
and both parameter sets. The list may come with the oracle.
If the oracle accepts queries over $K(T)$, the digit polynomials
of Section~\ref{sec:algorithm} give such a list over $K(T)$
using polynomially many operations in $B$.

If $K$ is finite of size $q<B$ and is given by a list of its
elements, let $d$ be the least positive integer with $q^d\ge B$.
Then $q^d<qB<B^2$. Enumerate monic degree-$d$ polynomials over
$K$, testing each for divisibility by all monic polynomials of
degrees $1,\ldots,\lfloor d/2\rfloor$. A reducible polynomial
has a factor in this degree range, and an irreducible of degree
$d$ exists over $K$. There are $q^d$ candidates and at most
$d q^d$ trial divisors per candidate. Since $q^d<B^2$ and
$d=O(\log B)$, the search takes polynomially many operations
in $B$. If $p(T)$ is the irreducible found, use $B$ distinct
residues of polynomials of degree less than $d$ in $K[T]/(p(T))$.
In this setup the oracle must accept queries in that quotient field.

For each tuple, the product formula for the $L_i$ gives the
query point using $O(rn^2)$ field operations. The enumeration
uses $2r$ counters of $O(\log B)$ bits and has bit cost polynomial
in $r$ and $\log B$ per tuple.

Put $L=\log_2(n+2)$ and $b=2+\lceil\log_2(k+1)\rceil$.
Both factors in the base of~\eqref{eq:queries} are at most
$(k+1)(n+2)^2$, so their binary logarithms are at most $bL$.
Also $\lceil\log_2 D\rceil\le bL$. Since $L\ge1$, we obtain
\[
 r\le(1+b h_k)L,
 \qquad
 \log_2 Q\le 2b(1+b h_k)L^2.
\]
Let $\tau(k)$ be a computable upper bound on the work to obtain $h_k$.
Since $B\le(k+1)(n+2)^2$, the total cost, including the setup and
all queries, is at most $\tau(k)+(Q+1)(n+k+r+2)^c$ for some absolute
positive integer $c$. Using $2^L=n+2$ and $L\le2^L$ gives
$n+k+r+2\le (k+2+b h_k)2^L$. Since $Q+1\le2Q$ and $L\le L^2$,
the total cost is at most
\begin{equation}\label{eq:black-box-cost}
 P(k)\,2^{A(k)L^2},
\end{equation}
where one may take $A(k)=2b(1+b h_k)+c$ and
$P(k)=\tau(k)+2(k+2+b h_k)^c$. This gives the claimed
quasipolynomial cost for fixed $k$.
\end{proof}

\paragraph{Direct grid for $r\ge n$.}
Each variable has degree at most $k$, so a direct grid of $k+1$
scalars per coordinate hits the class by Lemma~\ref{lem:product-grid}.
When $r\ge n$ it uses $(k+1)^n\le(D+1)^r\le Q$ queries.
For $D>1$, the decision can use the capped value $\min(h_k,n)$.
If it equals $n$, then $r\ge n$ because $\lceil\log_2 D\rceil\ge1$.
Otherwise it gives the exact $h_k$ and hence the exact $r$.
To compute the capped value, use the arithmetic of
Section~\ref{sec:running-time} with cap $n$ and extraction size
$2m+2$ in~\eqref{eq:support-bound}. The capped computation costs
a computable function of $k$ times a polynomial in $\log(n+2)$.
Generating the direct grid costs polynomial work per query, so
the same quasipolynomial bounds hold for this option. When $D=1$,
we have $n=k=r=1$ and can use the direct grid immediately.

\subsection{An exponent independent of the read bound}

\begin{proof}[Proof of Corollary~\ref{cor:absolute}]
Apply~\eqref{eq:black-box-cost} with $L=\log_2(n+2)$ and $A=A(k)$.
The inequality $AL^2\le L^3+4A^3/27$ follows from
\[
 L^3+\frac{4A^3}{27}-AL^2
       =\left(L-\frac{2A}{3}\right)^2\left(L+\frac{A}{3}\right)\ge0.
\]
Thus the asserted bound holds with
$f(k)=P(k)\,2^{\lceil 4A(k)^3/27\rceil}$.
\end{proof}

Any fixed real $C>2$ also gives an exponent independent of $k$.
Fix a positive integer $d$ with $d(C-2)\ge1$ and put $A=A(k)$.
For $L\ge A^d$ we have $L^{C-2}\ge A$, so $AL^2\le L^C$.
For $1\le L<A^d$ we have $AL^2\le A^{2d+1}$. Hence
\eqref{eq:black-box-cost} gives the bound $f_C(k)2^{(\log_2(n+2))^C}$
with the computable prefactor $f_C(k)=P(k)2^{A(k)^{2d+1}}$.

\section{Remarks}\label{sec:remarks}

\begin{remark}[Size of the explicit thresholds]\label{rem:bound}
To compute $H(1)$ in~\eqref{eq:support-bound}, take $t=1$ and
retain $M=4$ labels. In the proof of Lemma~\ref{lem:extract},
these parameters give $\beta=0$, $\rho=1$, $\gamma=2$ and
$\mu=7$. By~\eqref{eq:path-threshold}, $N_0=3^7=2187$, so
$H(1)=N(1,4)=2^{2187}$.

For the term $t=k$ in either maximum, the target $M$ is $4^k$
for $H(k)$ and $2\cdot 4^k+2$ for $h_k$. In both cases
$\gamma=2^{k^2}$ and $\mu=\gamma(M-1)+1\ge\gamma$, so
\[
 N_0=(\beta+1)\rho(\gamma+1)^\mu\ge2^\gamma=\twr_2(k^2).
\]
Thus $N(k,M)=\twr_k(N_0)\ge\twr_{k+2}(k^2)$, and each of
$H(k)$ and $h_k$ is at least $\twr_{k+2}(k^2)$.

For $n<H(k)$ the white-box radius is $\eta=n$, so step~2 can
try all $(k+1)^n$ points of $\sigma+\cG_{k+1}^n$. For example,
over $\F_2$ add two copies of $\prod_{i=1}^n x_i$ for $n\ge1$.
This read-two formula has two nonzero children, so step~1 retains
the root. The sum is zero, so step~2 exhausts all $3^n$ trials
there when $n<H(2)$. For fixed $k$, the bound $\eta\le H(k)-1$
gives the polynomial trial count in Section~\ref{sec:running-time}.
\end{remark}

\begin{remark}[Sharp support bound for read-once formulas]
For a read-once formula, Lemma~\ref{lem:witness} holds with $H=2$.
Let $f\ne0$ and let $\sigma$ be an anchor. If $f(\sigma)\ne0$, the
constant term of $f(\sigma+z)$ is a witness. Otherwise choose
a variable $x_i$ on which $f$ depends and set $z_j=0$ for $j\ne i$.
Along the path from the unique $x_i$ leaf to the root, every sibling
subtree contains no $x_i$ leaf and therefore takes its nonzero
value at $\sigma$. The coefficient of $z_i$ starts at $1$.
Addition preserves it, and multiplication scales it by the
nonzero sibling value. Hence it is nonzero at the root.

The one-leaf formula $x_1$ has anchor $0$ and shifts to $z_1$,
so support of size one is necessary. With $H=2$ and $k=1$,
step~2 tries at most the zero increment and one per coordinate,
for a total of at most $n+1$ trials per node.
\end{remark}

\begin{remark}[Open bounds for black-box testing]
For arbitrary-depth read-$k$ formulas over any field, two targets are
explicit hitting sets of size and enumeration cost $n^{O_k(1)}$ for
every fixed $k$, and a total cost bound of $2^{O((\log_2(n+2))^C)}$
with absolute constants for $1\le k\le\lfloor\log_2 n\rfloor$.

For the second target, a prefactor $f(k)\le 2^{O(k^a)}$ for
some absolute $a$ would suffice in Corollary~\ref{cor:absolute}.
With the thresholds above, $k=\lfloor\log_2 n\rfloor\ge2$ gives
$h_k\ge2^{k^2}\ge2^{k+1}>n$, so $r\ge n$. The direct grid in
Section~\ref{sec:black} then has $(k+1)^n$ points, which grows
faster than any quasipolynomial in $n$.
\end{remark}

\end{document}